\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\tr}{\top}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\hypersetup{
 pdftitle={The census reconstruction conjecture of Mossel and Peres},
 pdfauthor={Formal Phylogenetics},
 pdfsubject={Root information in the generation sizes of a multitype branching process},
 pdfkeywords={broadcasting on trees, total variation, census reconstruction, local limit theorem}
}
\title[Census reconstruction]{The census reconstruction conjecture\\
of Mossel and Peres}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
In a broadcasting tree each vertex sends its state through a noisy
channel to each of its $b$ children. A census counts the
vertices in each state at a given depth. For an ergodic channel,
Mossel and Peres conjectured that the census loses all information
about the root when $b|\lambda_2|^2=1$, where $\lambda_2$ is the
channel eigenvalue of second largest modulus. We prove the conjecture
for every finite irreducible channel and $b\ge2$.

Count distributions can have disjoint supports even when their rescaled
laws have the same weak limit. We identify a common lattice and
compare blocks of generations with Gaussian transitions.
Noise accumulated across the blocks overwhelms the root signal.

As an extension, we show that at this threshold the largest total
variation distance between census laws from different roots has order
$n^{-1/2}$ at depth $n$ for irreducible channels. For reducible
channels we characterize forgetting by a spectral test inside a
closed class and an extinction test outside it.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
Imagine trying to infer an ancestral state from its descendants.
You know how often each state occurs in the present generation,
but you do not know which individuals share a recent ancestor.
Can arbitrarily distant generations still tell the ancestral states apart?

Each vertex of the rooted $b$-ary tree has $b\ge2$ children.
Starting with a specified state at the root, a parent in state $i$
gives each child state $a$ with probability $M_{ia}$, independently
over all children and all parents given the current generation.
The same stochastic matrix $M$ on $q$ states applies throughout.
The \emph{census} $C_n$ counts the occurrences of each state at depth $n$.
Write $P_n^i$ for its law starting from $i$ and put
\begin{equation}\label{eq:tv}
 d_n(i,j)=\TV(P_n^i,P_n^j)
 =\tfrac12\sum_c|P_n^i(c)-P_n^j(c)|
 =\sup_{0\le f\le1}|\E_i f(C_n)-\E_j f(C_n)|.
\end{equation}
In the terminology of Mossel and Peres \cite[Definition~1.2]{mp},
reconstruction is \emph{census-solvable} if some fixed pair $i,j$ has
$\lim_{n\to\infty}d_n(i,j)>0$. A test may use exact counts, including
their residues modulo any integer.

For an irreducible $M$ on $q\ge2$ states, write $\lambda_2$ for
an eigenvalue of largest modulus among those different from $1$.
The branching of the tree competes with the attenuation of a signal
along each path. For an eigenvector of eigenvalue $\lambda_2$,
summing its values over a generation multiplies the conditional mean
by $b\lambda_2$ each step. At $b|\lambda_2|^2=1$ the square of the
signal grows at the same rate as the population.

Mossel and Peres posed the equality case after Theorem~1.5 in
their 2001 preprint, published in 2003 \cite{mp}. In his 2004 survey
Mossel states Conjecture~2 \cite[\S4]{survey} in these terms.
\begin{quote}
The reconstruction problem is not census solvable when
$b|\lambda_2(M)|^2=1$.
\end{quote}

\subsection{The answer}
At equality, the fluctuations contributed by successive generations
accumulate in every direction that can carry a persistent signal.
Even the best test based on the entire vector of counts loses its
advantage.
\begin{mainanswer}\label{thm:main}
Let $M$ be a finite irreducible stochastic matrix on at least two states.
On the $b$-ary tree, if $b|\lambda_2|^2=1$, then
\[
                 \lim_{n\to\infty} d_n(i,j)=0
                 \qquad\text{for every }i,j .
\]
\end{mainanswer}
Thus no pair satisfies the positive-limit condition.
The survey assumes irreducibility and aperiodicity \cite[\S2]{survey}.
At the indicated spectral bound an irreducible matrix automatically
has a positive power (Lemma~\ref{lem:primitive}). The theorem therefore
settles that conjecture. It allows zero transition probabilities,
complex eigenvalues and nontrivial Jordan blocks. Observing the
locations of the states gives a different reconstruction problem.

\subsection{Extensions}
How much information do the counts retain at large finite depths?
The error of the best test between equally likely roots $i,j$ is
$(1-d_n(i,j))/2$. We compare this error for each pair
with its analogue in a Gaussian experiment determined by $M$.

\begin{extension}[Critical rate and pairwise distances]\label{ext:profile}
For irreducible $M$ with $b|\lambda_2|^2\le1$, the normal comparison
in~\eqref{eq:profile} gives all $d_n(i,j)$ up to additive error
$O((n+1)^{-1})$. They are uniformly $O((n+1)^{-1/2})$.
At equality some fixed pair satisfies
$d_n(i,j)\ge c(n+1)^{-1/2}$ for all sufficiently large $n$,
with $c>0$.
\end{extension}
Constants may depend on the channel and branching factor.
In particular the largest distance has order $n^{-1/2}$ at equality.

What if some states cannot be reached from others?
Some transient states can persist among the descendants to arbitrary
depths. This possibility matters when
comparing specified roots, even if the state has zero stationary mass.
Call a set \emph{closed} if no transition leaves it. Every finite
nonempty channel has a nonempty closed irreducible class $R$.
Let $M_R$ and $Q$ be the principal submatrices on $R$ and on its
complement. Write $\rho$ for spectral radius, with value zero for
the empty matrix.

\begin{extension}[Arbitrary finite channels]\label{ext:classification}
Choose any closed irreducible class $R$. The census forgets every
root, meaning that all $d_n(i,j)$ tend to zero, if and only if
\[
  b|\lambda|^2\le1\quad\text{for every eigenvalue }\lambda\ne1
       \text{ of }M_R,\qquad b\rho(Q)\le1.
\]
\end{extension}
The first condition is vacuous on a singleton. The second says that
descendants outside $R$ eventually die out almost surely from every
starting state. It excludes a second closed class. For example, if
one state can be erased irreversibly, surviving copies can reveal the
root even at spectral equality (Example~\ref{ex:erasure}).

\subsection{Prior work}
The multitype branching process results of Kesten and Stigum
\cite{ks} underlie the threshold. Mossel \cite[Theorem~A]{m01}
credits the strict census inequalities for ergodic channels to joint
work with Peres. Above the threshold a linear statistic suffices.
Below it, Mossel and Peres \cite[Theorem~1.5]{mp} use independent
subtrees and a common support argument. They state the equality
result for Potts and asymmetric Ising channels
\cite[Theorem~1.6]{mp} and give a coupling for the three-state Potts
case in \S7. Their common support lemma explicitly assumes an
irreducible aperiodic channel \cite[Lemma~6.2]{mp}.
The distinction between this setting and unrestricted stochastic
matrices explains the extra extinction condition in
Theorem~\ref{ext:classification}.

Multitype limit theorems describe Gaussian fluctuations even when
Jordan blocks change the normalization
\cite[Theorem~3.5 and Corollary~5.2]{ksh}.
For binary majority on a binary tree Garnier-Brun, Kulka and
Lucibello \cite[(16) and the discussion preceding (22)]{gkl}
exhibit the critical inverse square root scale of the signal relative
to the noise. A weak limit or a moment ratio alone leaves open the
performance of tests that vary with depth. As Mossel observes
\cite[\S4]{survey}, parity alone could distinguish distributions
having the same weak limit after rescaling.

\subsection{Proof strategy}
We use the independent descendant blocks of
\cite[\S5]{m01} and \cite[\S6]{mp}. We find a lattice that works
for every sufficiently long block. Spreading each integer vector
uniformly over its own lattice cell preserves all testing information.
Fourier inversion then gives a local Gaussian approximation, including
a bound on the error weighted by squared displacement.

The first few blocks have too few parents for this approximation to
be accurate. We replace blocks starting at the leaves. By the time
a block near the root is replaced, the remaining Gaussian transitions
have smoothed any terminal test. Because the means agree, only a
quadratic error matters. We control it by comparing a power of a
matrix to many earlier powers using the characteristic polynomial
at different strides. This avoids choosing a normal form for a
possibly defective channel.

\section{Proof of the main theorem}\label{sec:main}

We work throughout this section with $q=d+1$, $d\ge1$,
$M$ irreducible and $b|\lambda_2|^2\le1$. Vectors are columns unless
specified otherwise. We use the maximum norm $\norm{\cdot}$.
Positive constants denoted by $C$ or $c$ can change from line to line.
They are independent of the depth, root and test.

\subsection{Tests and forests}
Starting from a list of parents, draw the children independently in
parent order and iterate. Splitting at an intermediate level gives
the conditional law by starting the remaining generations from that
list. Disjoint initial lists produce independent forests, whose counts
add. All these laws have finite support.

\begin{lemma}\label{lem:testing}
For every finite channel, the identities in~\eqref{eq:tv} hold and
$d_n(i,j)$ is nonincreasing in $n$. Census solvability is equivalent
to failure of $\max_{i,j}d_n(i,j)\to0$.
\end{lemma}
\begin{proof}
The difference of the two mass functions sums to zero.
Its positive and negative parts thus have equal mass. Either mass bounds
the absolute difference for any test in $[0,1]$, and the indicator of the
positive part attains the bound. The conditional law of the next census
depends on the parent list only through its counts, since permuting
the parents permutes independent summands. Conditional expectation
therefore turns every test at depth $n+1$ into a test at depth $n$
with the same range constraint. This proves monotonicity.
Each distance has a limit and there are only finitely many pairs.
\end{proof}

\subsection{The linear action of the channel}
We need a uniform estimate on powers even when the eigenvectors do
not span the space.

\begin{lemma}[Powers at a fixed stride]\label{lem:stride}
If $B$ is a real $d$ by $d$ matrix whose eigenvalues have modulus at
most one, there is a constant $D$ depending only on $d$ such that
for integers $s\ge0$, $n\ge ds$ and real $v$,
\[
 \norm{B^n v}^2\le D\sum_{p=1}^d\norm{B^{n-ps}v}^2 .
\]
\end{lemma}
\begin{proof}
The roots of the characteristic polynomial of $B^s$ are in the
closed unit disk. Each coefficient has modulus at most $2^d$ by
the elementary symmetric function formula. Multiply the
Cayley--Hamilton identity for $B^s$ by $B^{n-ds}$ and apply it
to $v$. The triangle inequality followed by Cauchy--Schwarz gives
the claim with $D=d4^d$.
\end{proof}

\begin{lemma}\label{lem:stationary}
There is a strictly positive stationary probability row $\pi$.
Every complex column fixed by $M$ is constant.
\end{lemma}
\begin{proof}
The constant column is fixed, so $M-I$ is singular. Take a nonzero
real fixed row $a$. Coordinatewise $|a|\le |a|M$, and the sums agree.
Normalize $|a|$ to get $\pi$. Since $\pi M^n=\pi$, every state
reachable from a positive coordinate has positive mass.
Irreducibility gives positivity everywhere. A real fixed column
attaining its maximum at $i$ has the same value at every state
reachable from $i$, by averaging with the corresponding row of each
power of $M$. Apply this to real and imaginary parts.
\end{proof}

Write $\bar x$ for deletion of the last coordinate of a $q$-vector,
$\tilde v$ for appending a zero to a $d$-vector, and
$P x=(x_i-x_q)_{i\le d}$. Define
\[
 B_{ia}=\sqrt b(M_{ia}-M_{qa})\quad(i,a\le d).
\]
Then $BP=\sqrt b\,PM$. Each eigenvalue $\lambda\ne1$ of $M$ gives
an eigenvalue $\sqrt b\,\lambda$ of $B$ by projecting an eigenvector.
Conversely if $Bv=zv$ for $v\ne0$, subtract the stationary mean from
$\tilde v$ to form $x=\tilde v-(\pi\tilde v)\mathbf1$. Then
$P(Mx-zx/\sqrt b)=0$, and this constant difference has stationary
mean zero. Thus $Mx=zx/\sqrt b$ and $z/\sqrt b\ne1$ by
Lemma~\ref{lem:stationary}. In particular $B$ satisfies
Lemma~\ref{lem:stride}. This decomposition into constants and
columns of stationary mean zero also shows that $1$ is simple for $M$.

\begin{lemma}\label{lem:primitive}
Some power $M^L$, with $L\ge1$, is strictly positive.
\end{lemma}
\begin{proof}
Put $v_{n,a}=PM^ne_a$ for the $a$th coordinate vector of $\R^q$.
Stochasticity gives $\norm{v_{n,a}}\le1$, and
$B^n v_{0,a}=b^{n/2}v_{n,a}$. At $n=ds$, $s\ge1$,
Lemma~\ref{lem:stride} gives
$b^n\norm{v_{n,a}}^2\le Dd b^{n-s}$.
Thus the entries of each column of $M^{ds}$ differ by at most
$2\sqrt{Dd}\,b^{-s/2}$. Their $\pi$-weighted average is $\pi_a>0$.
Take $s$ large enough that the bound is below $\min_a\pi_a$.
\end{proof}

Fix such an $L$ and put $H=2L$. Every $M^h$ for $h\ge L$ is
positive by multiplication on the left by a stochastic matrix.

\subsection{Conditional means and accumulated noise}
Let $\mathcal F_j$ record the tree through depth $j$. Write
$\widehat\pi=(\pi_a)_{a\le d}$ as a column and define
\[
 Y_j=b^{-j/2}(\overline{C_j}-b^j\widehat\pi),
 \qquad y_i=\overline{e_i}-\widehat\pi .
\]
Since the last centered count is minus the sum of the others,
the conditional mean $bM^\tr C_j$ of the next census gives
$\E[Y_{j+1}\mid\mathcal F_j]=B^\tr Y_j$ by stationarity. Hence
\begin{equation}\label{eq:mean}
 \E[Y_{j+h}\mid\mathcal F_j]=(B^h)^\tr Y_j.
\end{equation}

For a random state $J$ with law given by row $i$ of $M$, write
$\Var_{M_i}$ for variance under this law. Define the symmetric
matrix $W$ and the accumulated covariance $G_r$ by
\[
 v^\tr Wv=\sum_i\pi_i\Var_{M_i}(\tilde v_J),\qquad
 G_r=\sum_{t=0}^{r-1}(B^t)^\tr W B^t .
\]
In particular,
\begin{equation}\label{eq:energy}
 v^\tr G_rv=\sum_{t=0}^{r-1}(B^tv)^\tr W(B^tv).
\end{equation}
This is the cumulative variance in direction $v$ under the following
choice of averaging.
\begin{lemma}\label{lem:covariance}
For a single parent with specified state,
\begin{equation}\label{eq:covariance}
 \sum_i\pi_i\Var_i(v^\tr Y_h)=v^\tr G_hv .
\end{equation}
Moreover $G_r$ is positive definite for all $r\ge H$.
\end{lemma}
\begin{proof}
Let $m_i=\E_i(v^\tr Y_h)$ and $u_i=\Var_i(v^\tr Y_h)$.
The next projection is the sum of $b$ independent subtree projections
divided by $\sqrt b$. Conditioning on the child states gives
\[
 \Var_i(v^\tr Y_{h+1})=(Mu)_i+\Var_{M_i}(m_J).
\]
By~\eqref{eq:mean}, $m_j=(B^h v)^\tr y_j$, which differs from
$(\widetilde{B^h v})_j$ by a constant independent of $j$.
Averaging the recurrence under $\pi$ adds exactly the term $t=h$
of~\eqref{eq:energy} to the preceding average. At height zero the
conditional variance is zero.

If $v^\tr G_H v=0$, each $B^t v$, $t<H$, has zero $W$-form.
Thus the coordinates of $\widetilde{B^t v}$ are constant on the
positive entries of each row of $M$. For clarity, zero $W$-form
along $v,\ldots,B^{r-1}v$ implies that $\tilde v$ is constant on
endpoints of all paths of length $r$ from any given state.
The case $r=1$ is the row assertion. For the induction apply the
assertion at length $r-1$ to $Bv$. Its lift equals $\sqrt b M\tilde v$
up to a constant, so the row means at the penultimate states agree.
Every final value equals its row mean. Since $M^H$ is positive,
$\tilde v$ is constant everywhere. Its last coordinate is zero,
so $v=0$. The later sums only add nonnegative forms.
\end{proof}

\begin{lemma}\label{lem:energy}
There is a constant $K$ such that for every $r\ge H$,
\[
 (r+1)\norm{B^rv}^2\le K v^\tr G_rv .
\]
\end{lemma}
\begin{proof}
By compactness and Lemma~\ref{lem:covariance},
$\norm{w}^2\le C w^\tr G_Hw$. For $r\ge dH$ apply
Lemma~\ref{lem:stride} at $n=r$ for each stride $s=tH$ with
$1\le t\le m=\lfloor r/(dH)\rfloor$. Bound each
$\norm{B^{r-ptH}v}^2$ by $C$ times the terms of~\eqref{eq:energy}
with indices in $[r-ptH,r-ptH+H)$. For fixed $p$ these intervals
are disjoint in $[0,r)$. Summing in $t$ gives
$m\norm{B^rv}^2\le DCd\,v^\tr G_rv$. Use $r+1\le2dHm$.
For $H\le r<dH$ increase $K$ using $G_r\succeq G_H$.
\end{proof}

\begin{example}\label{ex:sparse}
Take $b=4$ and
\[
 M=\begin{pmatrix}0&3/4&1/4\\1&0&0\\0&1&0\end{pmatrix},
 \qquad \pi=(4,4,1)/9 .
\]
The characteristic polynomial is $(x-1)(x+1/2)^2$ and the
$-1/2$ eigenspace has dimension one. Direct substitution gives
$W=\operatorname{diag}(0,1/12)$, but $G_2$ is positive definite.
At every positive depth the first count is divisible by four,
since only parents in state two produce this state and all their
children have it. The integer lattice for the observation matters
even when the accumulated covariance is nonsingular.
\end{example}

\subsection{A common lattice and a reversible randomization}
We use a consequence of the support construction of Mossel and
Peres \cite[Lemma~6.2]{mp}. We need a common set of generators
at several consecutive heights.

\begin{lemma}\label{lem:lattice}
There are a full rank lattice $\Lambda\subseteq\mathbb Z^d$ and
a finite generating set $S$ containing $0$ such that for every root
and every $h\ge H$ the support of $\overline{C_h}$ contains $S$
and is contained in $\Lambda$.
\end{lemma}
\begin{proof}
At height $l\ge L$ any root can produce a pure level of any specified
state. Follow a positive path of length $l$ to that state, using the
same transition at every vertex of each generation. Let $S$ be the
union over roots of the supports at height $L$ after deletion.
It contains $0$ and $b^L e_a$ for $a\le d$, so it generates a full
rank lattice $\Lambda$. Splitting off the final $L$ generations
writes all later counts as sums of elements of $S$.
Conversely take $v\in S$ and a state that allows it. At level $h-L$
produce a pure level of that state. Have one subtree produce $v$
and the others produce $0$ in deleted coordinates. Each choice has
positive probability.
\end{proof}

Let $T$ be the linear map taking a lattice basis to the standard
basis, so $T\Lambda=\mathbb Z^d$. Put
\[
 D=[-1/2,1/2)^d,\qquad A=T^{-1}D,\qquad
 Z_n=Y_n+b^{-n/2}U,
\]
where $U$ is independent and uniform on $A$. Its mean is zero and it
has bounded support. The translates of $A$ by $\Lambda$ partition
$\R^d$ by coordinatewise rounding in the basis.
For $n\ge H$, rounding $T(b^{n/2}Z_n+b^n\widehat\pi)$ therefore
recovers the lattice coordinates of $\overline{C_n}$, and the total
$b^n$ determines the last count. A test of $Z_n$ can be averaged
over $U$ to give a test of $C_n$. In reverse one can set a test equal
to the prescribed count test on each corresponding cell and zero
elsewhere. In particular the distance between the laws of $Z_n$
for roots $i,j$ is exactly $d_n(i,j)$.

\subsection{The proportions concentrate}
Set
\[
 \delta_j=\sum_i|b^{-j} C_j(i)-\pi_i|,\qquad k=2(d+2),
 \qquad \varepsilon_j=b^{-j}+(j+1)^{-3}+(j+1)^k\delta_j .
\]
The polynomial factor will pay for integrating a uniform density
error over an expanding region.
\begin{lemma}\label{lem:concentration}
Uniformly in the starting state, $\E_i \varepsilon_j\le C(j+1)^{-3}$.
\end{lemma}
\begin{proof}
Choose $0<\eta<1$ with $(M^L)_{ia}\ge\eta\pi_a$.
For fixed $a$, the difference $(M^{n+L})_{ia}-\pi_a$ equals
\[
 \sum_l ((M^L)_{il}-\eta\pi_l)((M^n)_{la}-\pi_a).
\]
The maximum absolute difference thus contracts by a factor
$1-\eta$ every $L$ steps. Hence $|(M^n)_{ia}-\pi_a|\le C\alpha^n$
for some $0<\alpha<1$.
Write $X_n=b^{-n}C_n(a)$, of mean $(M^n)_{ia}$, and
$u_n(i)=\E_i(X_n-\pi_a)^2$. Squaring the average of $b$ independent
subtree proportions gives
\[
 b u_{n+1}(i)=(Mu_n)_i+(b-1)((M^{n+1})_{ia}-\pi_a)^2 .
\]
Choose $\max(1/b,\alpha^2)<\beta<1$. Induction gives
$u_n(i)\le D_0\beta^n$ whenever $D_0\ge1$ and
$D_0(b\beta-1)\ge b C^2$. Cauchy--Schwarz gives
$\E_i\delta_j\le q\sqrt{D_0}\,\beta^{j/2}$, which proves the bound.
\end{proof}

\subsection{A weighted local limit estimate}
Write $p_V$ for the centered normal density of positive definite
covariance $V$. Fix a list of $m=b^j$ parents at depth $j$ and
a height $H\le h\le2H$. Write
$\mu=(B^h)^\tr Y_j$. All the probabilities in the next lemma
are conditional on the list. It can have any composition.

\begin{lemma}\label{lem:local}
The density $p$ of $Z_{j+h}$ satisfies
\begin{equation}\label{eq:weighted}
 \int_{\R^d}(1+\norm{z-\mu}^2)
       |p(z)-p_{G_h}(z-\mu)|\,dz\le C \varepsilon_j .
\end{equation}
\end{lemma}
\begin{proof}
Fix $h$ for the moment. Let $a=b^{h/2}$, $s=\sqrt m$, $r=sa$.
A parent of type $i$ produces deleted counts $V_i$ at height $h$.
Take independent copies for distinct parents and put
\[
 X_i=(V_i-\E_i V_i)/a,\quad
 w(x)=e^{2\pi\mathrm i x},\quad
 \phi_i(t)=\E_i w(t^\tr TX_i),\quad
 q_i(t)=\tfrac12\E_i(2\pi t^\tr TX_i)^2 .
\]
The random vector $Y_{j+h}-\mu$ is the sum of these centered vectors
divided by $s$. In Fourier formulas $\pi$ without an index in a
scalar factor denotes the circle constant.

\smallskip\noindent\textit{Control on the Fourier cube.}
We claim that for $t\in aD$ and every parent type,
\begin{align}
 |\phi_i(t)|&\le e^{-c\norm t^2},&
 c\norm t^2\le q_i(t)&\le C\norm t^2,\label{eq:damping}\\
 |\phi_i(t)-e^{-q_i(t)}|&\le C\norm t^3 .\label{eq:third}
\end{align}
For a unit complex random variable with mean $\phi$, its expected
squared distance from $\phi$ is $1-|\phi|^2$.
At any atom of mass $p_0>0$ the squared distance is therefore at
most $(1-|\phi|^2)/p_0$. Apply this to the phases at $v$ and $0$
for $v\in S$ in Lemma~\ref{lem:lattice}. Their common centering
cancels, giving
\[
 |w(t^\tr Tv/a)-1|^2\le C_v(1-|\phi_i(t)|^2).
\]
The same inequality, with a constant depending on the vector,
holds for every $v\in\Lambda$ by taking negatives and finite sums
and using the triangle inequality on products of phases. Take
$v=T^{-1}e_l$ in turn for each coordinate. Since
$|w(x)-1|\ge4|x|$ for $|x|\le1/2$, we get
$1-|\phi_i(t)|\ge c\norm t^2$. Moreover
$1-|\phi_i(t)|\le1-\Re\phi_i(t)\le q_i(t)$ by the cosine inequality.
Finite support gives the upper bound in~\eqref{eq:damping}.
The quadratic bounds extend by homogeneity to all $t$.
Taylor expansion of the phase, using $\E_i X_i=0$ and bounded
third moments, gives $|\phi_i(t)-1+q_i(t)|\le C\norm t^3$.
Since $0\le e^{-x}-1+x\le x^2$ for $x\ge0$ and $aD$ is bounded,
this proves~\eqref{eq:third}.

\smallskip\noindent\textit{Products.}
Write $N_i=C_j(i)$, $\Psi(t)=\prod_i\phi_i(t/s)^{N_i}$ and
\[
 Q_0(t)=\sum_i\pi_i q_i(t)
       =\tfrac12(2\pi T^\tr t)^\tr G_h(2\pi T^\tr t).
\]
The last identity follows from~\eqref{eq:covariance}, since changing
the centering does not change a variance. For $t\in rD$, replace
one factor of $\Psi$ at a time by its quadratic exponential.
By~\eqref{eq:damping} and~\eqref{eq:third} the total cost is at most
\[
 C m\norm{t/s}^3 e^{-c(m-1)\norm{t/s}^2}
 \le C s^{-1}\norm t^3 e^{-c\norm t^2},
\]
using $\norm{t/s}\le a$. The resulting exponent in absolute value
is $\sum_i(N_i/m)q_i(t)$. It and $Q_0(t)$ are at least $c\norm t^2$
and differ by at most $C\delta_j\norm t^2$. Consequently
\begin{equation}\label{eq:product}
 |\Psi(t)-e^{-Q_0(t)}|
 \le C(s^{-1}\norm t^3+\delta_j\norm t^2)e^{-c\norm t^2}.
\end{equation}

\smallskip\noindent\textit{Inversion.}
For a given $z$ choose $u\in\Lambda$ with
$rz+b^{j+h}\widehat\pi-u\in A$ and set
$y=(u-b^{j+h}\widehat\pi)/r$. The density at $z$ is $r^d/|A|$
times the probability of deleted count $u$, with $|A|$ the volume
of $A$. For $v,u\in\Lambda$, the integral of
$w(t^\tr T(v-u)/r)$ over $rD$ equals $r^d\ind_{\{v=u\}}$ by
one-dimensional orthogonality in each coordinate. Averaging over $v$
gives
\[
 |A|p(z)=\int_{rD} w(-t^\tr T(y-\mu))\Psi(t)\,dt .
\]
The corresponding full-space integral with $y$ replaced by $z$
and $\Psi(t)$ by $e^{-Q_0(t)}$ is $K_0p_{G_h}(z-\mu)$ for a fixed
$K_0>0$. Indeed $e^{-Q_0}$ is proportional to the centered Gaussian
density with covariance $((2\pi)^2 TG_h T^\tr)^{-1}$. Its
characteristic function at $-2\pi T(z-\mu)$ is
$\exp(-(z-\mu)^\tr G_h^{-1}(z-\mu)/2)$, by the one-dimensional
Gaussian formula applied to this projection.

The phases differ by at most $2\pi d\norm t/r$ since
$rT(z-y)\in D$. Outside $rD$ we have $1\le2\norm t/r$.
Thus~\eqref{eq:product} bounds the difference of the integrands,
extending the first by zero, by
\[
 C(s^{-1}+\delta_j)(1+\norm t^2+\norm t^3)e^{-c\norm t^2}.
\]
The envelope is integrable. For $g(z)=p_{G_h}(z-\mu)$ and some
fixed $K_1>0$, this proves $\sup_z|p(z)-K_1 g(z)|\le
C(s^{-1}+\delta_j)$.

\smallskip\noindent\textit{Weight and normalization.}
The fourth moment of $p$ about $\mu$ is bounded uniformly in the
list. Indeed for independent centered scalar variables the fourth
moment of their sum is the sum of their fourth moments plus six
times the sum over unordered pairs of products of second moments.
In each coordinate the fourth moment before division by $s$ is
$O(m^2)$. Sum over coordinates and use the bounded cell noise.
The Gaussian fourth moment about $\mu$ is fixed as well.

Put $x=\norm{z-\mu}$ and take $R\ge1$. On $x\le R$ use the uniform
bound and volume $(2R)^d$. On $x>R$ use $1+x^2\le 2x^4/R^2$.
This gives
\[
 \int (1+x^2)|p-K_1g|
 \le C\{R^{d+2}(s^{-1}+\delta_j)+R^{-2}\}.
\]
Since both densities integrate to one, $|1-K_1|$ is bounded by
the left hand side. Using $\int(1+x^2)g=O(1)$ gives the same
estimate with $K_1$ replaced by one, at the cost of a constant.
Set $R=(j+1)^2$ and use $(j+1)^k b^{-j/2}=O((j+1)^{-3})$.
Taking the largest constant for $H\le h\le2H$ proves the lemma.
\end{proof}

\subsection{How later generations smooth a test}
For measurable $0\le f\le1$ put
\[
 \mathcal P_r f(x)=\int f(z)p_{G_r}(z-(B^r)^\tr x)\,dz
 \quad(r\ge H),\qquad \mathcal P_0 f=f .
\]
For $h,r\ge H$, independent normal vectors of covariances $G_h,G_r$
combine after the first is multiplied by $(B^r)^\tr$ to give
covariance
\[
    G_r+(B^r)^\tr G_h B^r=G_{h+r}.
\]
This proves $\mathcal P_h\mathcal P_r=\mathcal P_{h+r}$.
Equivalently, for $U,V$ positive definite, $T_0$ linear and
$G=V+T_0UT_0^\tr$, substitute $y=w+UT_0^\tr G^{-1}z$ in the
convolution. The exponent's quadratic form becomes
\[
 y^\tr U^{-1}y+(z-T_0y)^\tr V^{-1}(z-T_0y)
 =z^\tr G^{-1}z+w^\tr U^{-1}w+(T_0w)^\tr V^{-1}T_0w .
\]
Integration gives a constant times $p_G$, and the mass fixes the
constant as one.

\begin{lemma}\label{lem:smooth}
For $r\ge H$ and every $x$ there is a linear form $\ell_x$ such that
\[
 | \mathcal P_r f(x+w)-\mathcal P_r f(x)-\ell_x(w)|
 \le \frac{C}{r+1}\norm w^2.
\]
The Lipschitz constant of $\mathcal P_r f$ is at most $C/\sqrt{r+1}$.
\end{lemma}
\begin{proof}
Set $V=G_r$, $u=(B^r)^\tr x$, $a=(B^r)^\tr w$,
$q_0=a^\tr V^{-1}a$ and $\sigma(z)=a^\tr V^{-1}(z-u)$.
The ratio of the densities at means $u+a$ and $u$ is
$\exp(\sigma(z)-q_0/2)\ge1+\sigma(z)-q_0/2$.
The score $\sigma$ has mean zero under the latter density.
Multiply the inequality by $f$ and then by $1-f$ and integrate.
This bounds the absolute error after subtracting the linear term
$\ell_x(w)=\int f(z)\sigma(z)p_V(z-u)\,dz$ by $q_0/2$.

Put $v=V^{-1}a$. Then $q_0=v^\tr Vv=(B^rv)^\tr w$, so
Lemma~\ref{lem:energy} gives
\[
 (r+1)q_0^2\le d^2K q_0\norm w^2 .
\]
This proves the quadratic estimate. For any function taking values
in $[0,1]$ with such an estimate of coefficient $L_0>0$, replace
$w\ne0$ by $tw$ with $t=1/(\sqrt{L_0}\norm w)$.
The range bound gives $|t\ell_x(w)|\le2$. When
$\sqrt{L_0}\norm w\le1$ this bounds the full increment by
$3\sqrt{L_0}\norm w$ and otherwise the range alone suffices.
\end{proof}

\subsection{Replacing the blocks}
\begin{proposition}\label{prop:comparison}
For every $n\ge H$, every starting state $i$ and every measurable
test $0\le f\le1$,
\[
 |\E_i f(Z_n)-\mathcal P_n f(y_i)|\le C/(n+1).
\]
\end{proposition}
\begin{proof}
Partition $n$ into blocks of length $H$, adding any remainder to
the final block. At a cut $j<n$ use the quantity
$\E_i\mathcal P_{n-j} f(Y_j)$, and at $j=n$ use $\E_i f(Z_n)$.
Consider a block of length $h$ starting at $j$ with $r=n-j-h$
levels left. Put $g=\mathcal P_r f$. Condition on $\mathcal F_j$.
The quantity at the earlier cut integrates $g$ against the normal
density of mean $\mu=(B^h)^\tr Y_j$ and covariance $G_h$,
by the composition rule.

If $r=0$, the terminal conditional expectation integrates $g=f$
against the density of $Z_{j+h}$, so Lemma~\ref{lem:local} bounds
the difference by $C \varepsilon_j$. Otherwise $r\ge H$. These two densities
have the same mass and mean, since $\E U=0$ and~\eqref{eq:mean}
holds. Subtract $g(\mu)+\ell_\mu(z-\mu)$ from the test. By
Lemmas~\ref{lem:smooth} and~\ref{lem:local}, the resulting integral
difference is at most $C \varepsilon_j/(r+1)$ in absolute value. The actual
later cut uses $Y_{j+h}$. Apply the same quadratic estimate about
each cell center. Its linear term averages to zero, so removing
the cell noise costs at most $C b^{-(j+h)}/(r+1)\le C \varepsilon_j/(r+1)$.

Taking expectations and using Lemma~\ref{lem:concentration}, we get
an error at most $C/((j+1)^3(r+1))$ per block. Since
$n+1\le(2H+1)(j+1)(r+1)$, the sum is bounded by
$C(n+1)^{-1}\sum_{j\ge0}(j+1)^{-2}$. Telescoping proves the claim.
\end{proof}

\begin{proof}[Proof of the main theorem]
By exact recovery from the cells, Proposition~\ref{prop:comparison}
and Lemma~\ref{lem:smooth} give
\[
 d_n(i,j)\le 2C/(n+1)+ C\norm{y_i-y_j}/\sqrt{n+1}.
\]
The bound tends to zero uniformly in the roots. By
Lemma~\ref{lem:testing} this rules out census solvability.
\end{proof}

\section{The pairwise distance and the critical rate}

We prove Theorem~\ref{ext:profile}. Let $\Phi$ be the distribution
function of the standard real normal law. For $n\ge H$ write
\[
 m_n=(B^n)^\tr(y_i-y_j),\qquad
 t_n=\sqrt{m_n^\tr G_n^{-1}m_n}.
\]
The comparison is
\begin{equation}\label{eq:profile}
 d_n(i,j)=2\Phi(t_n/2)-1+O((n+1)^{-1}).
\end{equation}
The separation of the two predicted means is thus measured in units
set by the full accumulated covariance.

\subsection{The optimal Gaussian test}
Total variation of the two cell laws is $d_n(i,j)$. By
Proposition~\ref{prop:comparison} and the triangle inequality it
differs by at most $2C/(n+1)$ from that of the two Gaussian laws
with respective means $(B^n)^\tr y_i,(B^n)^\tr y_j$ and common
covariance $G_n$.

For means $x,y$, common covariance $V\succ0$, $a=x-y\ne0$ and
$t=\sqrt{a^\tr V^{-1}a}$, put $Z(z)=a^\tr V^{-1}z/t$.
The density ratio for $x$ against $y$ is
$\exp(tZ(z-y)-t^2/2)$. Hence the indicator of $Z(z-y)\le t/2$
attains the distance, by integrating the positive part of the
difference in the opposite order. Under the centered normal $Z$
is standard normal. Indeed for any real $s$,
\[
          e^{s Z(z)}p_V(z)=e^{s^2/2}p_V(z-sa/t),
\]
so the moment generating function is $e^{s^2/2}$.
The halfspace probabilities differ by $\Phi(t/2)-\Phi(-t/2)$.
The same formula gives zero for equal means, proving~\eqref{eq:profile}.

\subsection{A single pair of roots suffices}
Suppose $b|\lambda_2|^2=1$. Take an eigenvector $u+\mathrm iv$
of $B$ for an eigenvalue of modulus one. Choose $a\le d$ for which
$u_a^2+v_a^2=c_0>0$. The pair $i=a$, $j=q$ gives $y_i-y_j=e_a$.
Multiplication by a unit complex number rotates real and imaginary
parts together. Consequently
\[
 (u^\tr m_n)^2+(v^\tr m_n)^2=c_0,\qquad
 u^\tr G_nu+v^\tr G_nv=n(u^\tr Wu+v^\tr Wv).
\]
The second identity follows term by term from~\eqref{eq:energy}.
At $n=H$, positive definiteness of $G_H$ shows that the coefficient
of $n$ is positive.
Applying Cauchy--Schwarz for the $G_n$ inner product to $u,v$
against $G_n^{-1}m_n$ gives
$c_0\le n(u^\tr Wu+v^\tr Wv)t_n^2$.
Thus $t_n\ge c/\sqrt n$ for this fixed pair, even if the real
and imaginary parts oscillate with $n$.

The normal density has a positive minimum on $[0,1/2]$, whence
$2\Phi(t/2)-1\ge c'\min(t,1)$ for $t\ge0$.
The error in~\eqref{eq:profile} is eventually smaller than half
the resulting lower bound. Together with the upper bound proved
in Section~\ref{sec:main}, this proves Theorem~\ref{ext:profile}.

\section{Forgetting on an arbitrary finite channel}

We prove Theorem~\ref{ext:classification}. In this section $M$
is any stochastic matrix on a finite nonempty state space. We first
decide what happens inside a closed irreducible class. We then show
exactly when that answer carries over to all starting states.

\subsection{Inside the class}
\begin{lemma}\label{lem:class}
There exists a nonempty closed irreducible class.
\end{lemma}
\begin{proof}
Choose a state from which the set of reachable states, including
itself, has minimum size. From each member of that set all reachable
states still lie in the set by transitivity. Minimality gives equality
and hence irreducibility and closure. Powers of the restricted matrix
agree on this set with the restrictions of powers, by induction
using closure at the first step.
\end{proof}

The following supercritical implication is the classical eigenvector
argument \cite[Theorem~A]{m01}, \cite[\S5]{mp}. We give it for
specified roots and without an irreducibility assumption.
\begin{lemma}\label{lem:strict}
If $M$ has an eigenvalue $\lambda\ne1$ with $b|\lambda|^2>1$,
there are $i,j$ and $\varepsilon>0$ with
$d_n(i,j)\ge\varepsilon$ for every $n$.
\end{lemma}
\begin{proof}
Take an eigenvector $u+\mathrm iv$. It is nonconstant, so choose
$i,j$ for which the squared modulus of its entry difference is
$c>0$. Set $r=|\lambda|^2$ and take $K$ bounding the squared
moduli of its entries. For $w=u,v$ let
$S_n(w)=b^{-n}w^\tr C_n$. Its mean under root $i$ is $(M^nw)_i$.
The sum over the two components of the squared differences of
means is $cr^n$, and each squared mean is at most $Kr^n$.

For either component the second moments $s_n(i)=\E_i S_n(w)^2$
satisfy, by expanding the square of the average of independent
subtree scores,
\[
 b s_{n+1}(i)=(Ms_n)_i+(b-1)((M^{n+1}w)_i)^2.
\]
Hence $s_n(i)\le Cr^n$ by induction if $C\ge K$ and
$(br-1)C\ge (b-1)rK$.
Truncating a statistic $f$ to $[-A,A]$ costs at most $f^2/A$
pointwise. By rescaling the truncated test to $[0,1]$ we get
\[
 |\E_i f-\E_j f|\le2A d_n(i,j)+(\E_i f^2+\E_j f^2)/A .
\]
Choose $D>0$ with $8(1+C)^2/D^2<c$ and set $A=D\sqrt{r^n}$.
If $d_n(i,j)\le D^{-2}$, each mean difference is at most
$2(1+C)\sqrt{r^n}/D$, contradicting their squared sum.
\end{proof}

Starting in a closed class $R$, every label stays in $R$. The
full census law is exactly the law for $M_R$ extended by zero
counts, by induction over generations. Tests pull back and extend,
so distances agree. By the main proof and Lemma~\ref{lem:strict},
forgetting within $R$ is equivalent to the first condition of
Theorem~\ref{ext:classification}, with a singleton immediate.

\subsection{Leaving no descendants outside the class}
Let $R$ be any nonempty closed set, and let $s_n(i)$ be the
probability of at least one vertex outside $R$ at depth $n$
starting from $i$. The initial vector is $\ind_{R^c}$.
Independence of the child subtrees gives
\begin{equation}\label{eq:survival}
 s_{n+1}(i)=1-\bigl(1-(Ms_n)_i\bigr)^b .
\end{equation}
All $s_n$ vanish on $R$. The map on the right is increasing on the
unit cube and $s_1\le s_0$, so the vectors decrease to a fixed
point $s$. We call $s=0$ extinction outside $R$.

\begin{lemma}\label{lem:transfer}
Suppose that the census forgets roots in $R$. It forgets all roots
if and only if there is extinction outside $R$.
\end{lemma}
\begin{proof}
Compare any root to a fixed $a\in R$, testing for a positive count
outside $R$. This proves necessity.

For sufficiency fix a cut at depth $l$ and a remaining height $m$.
Condition on the list of states at the cut. If all $b^l$ states
are in $R$, replace them by $a$ one at a time. Conditional on the contributions of the
other independent subtrees, a test of the total is a test of the
one remaining census. Thus the error from the replacements is at
most $b^l\max_{i,j\in R}d_m(i,j)$. On the complementary event use
the bound one. Comparing two starting roots to the common forest
of $b^l$ copies of $a$ gives
\[
 \max_{i,j}d_{l+m}(i,j)
 \le 2\max_i s_l(i)+2b^l\max_{i,j\in R}d_m(i,j).
\]
Take $l$ large first and then $m$ large with $l$ fixed.
\end{proof}

\subsection{The spectral extinction test}
The population killed on entering $R$ is a multitype branching
process of mean matrix $bQ$. Its extinction test is a special
case of Sevast'yanov's criterion \cite[Ch.~V, \S1, Theorem~5]{sev},
also stated in \cite[Theorem~2]{cl}. A type cannot have exactly one
child in a given class almost surely, since the number is binomial
with $b\ge2$. We give a direct proof covering a reducible $Q$ as well.

\begin{lemma}\label{lem:extinction}
Extinction fails precisely when some nonzero $u\ge0$, vanishing on
$R$, satisfies $b(Mu)_i>u_i$ wherever $u_i>0$.
\end{lemma}
\begin{proof}
If $s\ne0$, use $u=s$ in~\eqref{eq:survival} at the fixed point
and $1-(1-x)^b<bx$ for $0<x\le1$. Conversely the derivative at
zero of $t\mapsto1-(1-t(Mu)_i)^b$ is $b(Mu)_i$.
By finiteness a small $t>0$ gives $tu\le\ind_{R^c}$ with the map
in~\eqref{eq:survival} sending $tu$ to a vector at least $tu$,
including the zero coordinates. Monotonicity yields $s\ge tu$.
\end{proof}

\begin{lemma}\label{lem:threshold}
If the census forgets roots in $R$, it forgets all roots exactly
when $b\rho(Q)\le1$.
\end{lemma}
\begin{proof}
Let $T_1$ be $bQ$ padded by zero rows and columns on $R$.
If $T_1$ has an eigenvalue of modulus greater than one, its
eigenvector vanishes on $R$ and the absolute values of the entries
give the vector in Lemma~\ref{lem:extinction} by the triangle
inequality.

Conversely, given such a vector choose $t>1$ with $tu\le T_1u$.
Nonnegativity gives $t^s T_1^mu\le T_1^{m+s}u$ for all $m,s$.
If $b\rho(Q)\le1$, apply Lemma~\ref{lem:stride} to $T_1$ at $n=qs$
in dimension $q$. Each earlier power on the right applied to $u$
has norm at most $t^{-s}\norm{T_1^nu}$. Since $T_1^nu\ne0$,
this would give $t^{2s}\le Dq$ for every $s$, a contradiction.
The claim follows by Lemmas~\ref{lem:extinction}
and~\ref{lem:transfer}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:classification}]
Forgetting on all roots requires forgetting on the chosen closed
irreducible class. This is exactly the first spectral condition.
Given that condition, Lemma~\ref{lem:threshold} identifies the
remaining requirement as the second one.
\end{proof}

\begin{example}[Irreversible erasure]\label{ex:erasure}
Consider
\[
 M=\begin{pmatrix}p&1-p\\0&1\end{pmatrix},\qquad 0<p<1 .
\]
The second state is absorbing. A first state can pass down only
along an unbroken path of copies, as in the percolation viewpoint
of \cite[Proposition~10]{m01}. The eigenvalues are $1,p$, yet
forgetting for both roots holds precisely when $bp\le1$.
In particular $p=1/\sqrt b$ gives spectral equality with a positive
limiting distance. Even $1/b<p<1/\sqrt b$ permits survival.
Thus an unrestricted reading of the spectral assertion in
\cite[Theorem~1.5 and the following conjecture]{mp} would fail.
The ergodic formulation in \cite{survey} excludes this example.
\end{example}

\section{Discussion}

\subsection{Mathematical implications and limitations}
A statistic of the counts can use a congruence condition, a nonlinear
function of several coordinates or a projection chosen separately at
each depth. The same bound controls all of them. In contrast, the
locations of the states allow a test to treat descendants according
to which ancestor they share. Passing to counts removes precisely
this information. The proof gives no bound for such a test of the
labelled generation.

The two inequalities in Theorem~\ref{ext:classification} have different
origins. Within the closed class the root signal competes with random
fluctuations. Outside it even one surviving individual can distinguish
a transient root from a root in the class. At equality in the extinction
test such survival becomes unlikely, but its probability need not be
controlled by the argument for the closed class.

\subsection{Open questions and promising directions}
Suppose the census forgets roots in $R$ and $b\rho(Q)=1$.
What is the rate of forgetting when one critical class outside $R$
can reach another? The survival probability
gives a lower bound and Lemma~\ref{lem:transfer} gives an upper bound
by cutting the tree. The factor $b^l$ in that bound comes from
replacing each descendant separately. Comparing the conditional sums directly
could account for their combined fluctuations.

For a spherically symmetric tree with varying offspring numbers,
which condition replaces spectral equality? The conditional means
and covariances still have recursions. A natural starting point is
a bounded sequence of branching numbers for which the rescaled
mean has neither exponential growth nor exponential decay.
One needs control of the final signal by the accumulated noise
along that sequence and a lattice estimate uniform over the
possible blocks.

\subsection{AI usage}
The-Anh Vu-Le directed the research. AI tools developed the mathematical
arguments, wrote the article and software, and formalized the proofs.
Separate AI reviews examined the literature, mathematics, formal
statements and exposition. No human verification of the mathematics
is claimed.

\subsection{Lean formalization}
The Lean library \cite{lean} defines independent offspring draws on
lists and obtains the census law by iterating this process. It proves
the equality in~\eqref{eq:tv}, the limiting criterion of
Lemma~\ref{lem:testing}, the main theorem and
Theorems~\ref{ext:profile} and~\ref{ext:classification}, including
the pairwise formula~\eqref{eq:profile} and the erasure example.
The proof includes the lattice construction, Fourier estimate,
Gaussian comparison and extinction criterion.

States are indexed by a finite ordinal. The spectral bound is
expressed for each complex eigenvalue different from one on the
irreducible class. A finite injection enumerates that class, and
the complement block is padded with zeros. The formalization uses
finite generation laws and limits of their distances. It does not
construct a probability measure on infinite labelled trees.
The numerical illustration in Example~\ref{ex:sparse} is outside
the formalization.

\end{document}